\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\El}{\operatorname{El}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\hpo}{\amalg^{h}}
\newcommand{\sSet}{\mathbf{sSet}}
\newcommand{\Mor}{\operatorname{Mor}}
\newcommand{\Ob}{\operatorname{Ob}}
\title{Grothendieck's total presheaves can have nontotal categories of elements, and totally dwy\'erienne sieves compose.\\[0.35em]
\large A counterexample from Hatcher's complex and a sieve criterion for Hackney, Ozornova, Riehl and Rovelli's discrete flatness}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra}
\hypersetup{pdftitle={Grothendieck's total presheaves can have nontotal categories of elements, and totally dwy\'erienne sieves compose. A counterexample from Hatcher's complex and a sieve criterion for Hackney, Ozornova, Riehl and Rovelli's discrete flatness},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A totally aspherical presheaf in Grothendieck's sense can have a
nontotal category of elements for weak homotopy equivalences.
Six arrows in the category of elements are necessary and sufficient.
Totality is equivalent to weak contractibility of that category
together with integral acyclicity of every component of each set
action pulled back from the base. For a full sieve, weak
contractibility of the components in the corresponding action test
characterizes discrete flatness in the sense of Hackney, Ozornova,
Riehl and Rovelli. Hatcher's acyclic complex gives a finite sieve
which is a weak equivalence after every cobase change but fails
Grothendieck's crossing-presheaf condition. For every fundamental
localizer, his strictly aspherical functors compose, as do his
totally aspherical functors. For weak homotopy equivalences,
totally dwy\'erienne sieves compose, whereas dwy\'erienne sieves
can fail to compose even on finite categories.
The action criterion rests on Quillen's Theorem~A, and the composition
of totally dwy\'erienne sieves on a common-successor argument dual to
Hua's doubling argument for Theorem~73.5(1) of his Lean~4 statements
of Grothendieck's working notes.
\end{abstract}

\section{The two converses}
\label{sec:questions}

A presheaf can pass every change of base and still fail the same
test on its category of elements. Grothendieck asks whether this
is possible immediately after Proposition~8 of \emph{Les
D\'erivateurs} \cite[XII, V.2.3, p.~66, manuscript pp.~93--94]{Groth}.
We give counterexamples for the localizer of weak homotopy
equivalences. The size bound counts identities.

All categories are small. Write \(BC=|NC|\), and call \(C\)
contractible if \(BC\) is weakly contractible. Let
\(H:U^{\op}\to\Set\) be a presheaf. In its category of elements
\(E=U/H\) a map \((u,h)\to(v,k)\) is a map \(f:u\to v\) with
\(H(f)k=h\). Write \(\pi:E\to U\) for the projection.
For \(p:U\to V\), write \(p_!\) for ordinary left Kan extension
along \(p^{\op}\). Following Grothendieck
\cite[XII, V.2.3, Definition~1, p.~63, manuscript pp.~88--89]{Groth},
call \(H\) \emph{total} if \(V/p_!H\) is contractible for every
\(p\). A category is \emph{total} if its terminal presheaf is
total. This is a condition on changes of base, distinct from the
diagonal condition in the theory of test categories.

Grothendieck proves that totality of \(E\) implies totality of
\(H\): the pointwise formula gives \(\pi_!1_E=H\), so one can
apply the test for \(E\) to \(p\pi\). As he observes, these are
only the functors out of \(E\) that factor through \(U\).

\begin{theorem}\label{thm:min}
There are total presheaves \(H\) with \(U/H\) not total. For any
such presheaf,
\[
 |\Mor U|\geq 2,\qquad |\Ob(U/H)|\geq 2,\qquad
 |\Mor(U/H)|\geq 6.
\]
The triples \((2,3,6)\) and \((3,2,6)\) occur, but no example has
both two base arrows and two elements.
\end{theorem}

The other converse concerns a full sieve \(U\subseteq X\): an
arrow ending in \(U\) starts there. For \(t\in X\setminus U\)
its crossing presheaf is \(H_t=X(-,t)|_U\). In Grothendieck's
terminology the inclusion is \emph{dwy\'erienne} if every nonempty
\(H_t\) is total, and \emph{totally dwy\'erienne} if every
nonempty \(U/H_t\) is total. A sieve is a \emph{couniversal weak
equivalence} if \(V\to V\amalg_U X\) is a weak equivalence for
every \(U\to V\). Grothendieck asks whether even this last
condition forces the sieve to be dwy\'erienne
\cite[XII, V.2.4, Definition~2 and Question~(a), pp.~75--76,
manuscript pp.~109--111]{Groth}.

\begin{theorem}\label{thm:collage}
There is a couniversal weak equivalence of finite categories
\(U\subset X\) which is a full sieve but is not dwy\'erienne.
The category \(X\) has two objects and \(63\) arrows, and its
complement of \(U\) is the one-object discrete category.
\end{theorem}

The qualification about the complement matters. Grothendieck
singles it out as a positive case. His proof assumes the strong
form of \(\mathrm W(7\,\mathrm{bis})\), which he believed ordinary
weak equivalences to satisfy; they do not
(Section~\ref{sec:finite}, p.~\pageref{sec:finite}).
Our example uses the acyclic complex of Hatcher
\cite[Example~2.38, p.~142]{Hatcher}. We realize it by a finite
presheaf whose integral linearization is projective. This makes
acyclicity persist under all changes of base without removing the
fundamental group at the identity.

Hackney, Ozornova, Riehl and Rovelli ask which inclusions are
\emph{discretely flat} \cite[after Example~3.5, p.~2179]{HORR}.
They show that flatness gives homotopy pushouts. For full sieves
we give a necessary and sufficient test on ordinary sets
(Theorem~\ref{thm:flat}, p.~\pageref{thm:flat}); it distinguishes
this condition from both of Grothendieck's. We make no assertion
for arbitrary inclusions.

\paragraph{Methods and results.}
A nerve string over the base is specified by its last label.
This describes split gluings (p.~\pageref{lem:glue}), the
two examples (p.~\pageref{ex:small}) and linearization
(p.~\pageref{lem:lin}). Adding a source turns the missing tests
into cones: this gives the action criterion (p.~\pageref{thm:test}),
the lower bound (p.~\pageref{sec:lower}) and the necessity of
the flatness test. Adding a target instead gives the couniversal
criterion (p.~\pageref{prop:cone}).

Grothendieck also asks which of his asphericity conditions are
preserved by composition
\cite[XII, V.2.4, after Corollary~3, p.~77, manuscript
pp.~113--114]{Groth}. For every fundamental localizer, strict
and total functors each compose (Theorem~\ref{thm:strict-total-composition}).
For weak homotopy equivalences, totally dwy\'erienne sieves compose
but dwy\'erienne sieves can fail to compose
(Corollaries~\ref{cor:total-dwyer-composition} and~\ref{cor:comp}).
The positive sieve result uses the common-successor argument dual
to Hua's proof of Theorem~73.5(1)
\cite[pp.~364--365]{Hua}.

\section{Split gluings and the two small examples}\label{sec:small}

We use Grothendieck's gluing idea with a splitting \emph{of
presheaves}. His comments on Proposition~9(b)
\cite[XII, pp.~68--70, notes 68--72]{Groth} explain why a
retraction of the underlying categories does not suffice.
The point here is that the splitting must survive left Kan extension.

\begin{lemma}\label{lem:glue}
Let \(P\leftarrow D\to Q\) be a diagram of total presheaves
with one leg a split monomorphism. Its pushout is total.
Every retract of a representable is total.
\end{lemma}
\begin{proof}
Extension carries representables to representables and preserves
splittings. The nerve of the elements of a retract is a retract
of the nerve of the elements, and a representable has a terminal
element. This proves the second assertion. For the first, after
any extension to \(V\) we still have a pushout with one split leg.
For a presheaf \(F\) on \(V\),
\begin{equation}\label{eq:last}
 N(V/F)_q=\coprod_{v_0\to\cdots\to v_q} F(v_q).
\end{equation}
Thus taking the nerve of the elements preserves pushouts and
monomorphisms. The result is a pushout of contractible simplicial
sets along a cofibration, hence contractible by the gluing lemma
\cite[II, Lemma~8.8, p.~127]{GJ}.
\end{proof}

Regard a monoid as a category with one object; multiplication
is composition. An arrow \(x\to y\) in the elements of a right
act is an \(m\) such that \(x=ym\).
For the following non-totality tests we use the elementary
consequence of the action criterion proved below: every component
of every covariant set action on a total category has zero
positive integral homology.

\paragraph{Two base arrows.}\label{ex:small}
Take \(J=\{1,e\}\) with \(e^2=e\) and
\[
 T=J\amalg_{eJ}J=\{z,h_1,h_2\}.
\]
Here \(h_1,h_2\) are the copies of \(1\), and \(e\) acts
constantly with value \(z\). Left multiplication by \(e\)
splits the inclusion of \(eJ\), so \(T\) is total by
Lemma~\ref{lem:glue}. Besides identities the elements have the
loop \(e\) at \(z\) and one arrow from \(z\) to each \(h_i\).
There is no common successor of the two tips.

For a direct homology witness, take the action with two values
at \(z\), one at each tip and the loop acting as the identity.
Forgetting the loops in its elements gives a retraction onto
the category with two sources, two sinks and all four edges:
the section takes each edge to its unique lift with that source.
The latter nerve is a circle. Hence \(J/T\) is not total.

\paragraph{Two elements.}
Let \(M=\{1,e,0\}\) with multiplication the minimum for
\(0<e<1\). Take the quotient
\[
 S=M\amalg_{eM}0M=\{z,h\}.
\]
The second leg collapses \(eM\) to \(0\); the first splits
by multiplication by \(e\). Both \(0M\) and \(eM\) are
retracts of \(M\). Thus \(S\) is total, although one leg of
the gluing is not injective. The elements have three loops at
\(z\) including its identity, the identity at \(h\), and
arrows \(e,0:z\to h\). They cannot be equalized by an arrow
out of \(h\).

Here one must account for the relations between the two
parallel arrows and the loops at \(z\). Take an action sending
\(z\) to \(\{s,t\}\), the loop \(e\) to the identity,
the loop \(0\) to the constant at \(s\), and \(h\) to a
singleton. In the elements, the two arrows from \((z,t)\)
to the sink have the same boundary. The integral cochain
taking value one on the arrow labelled \(e\) from \((z,t)\)
to the sink and zero elsewhere is a cocycle. Indeed, the
only maps ending at \((z,t)\) are loops labelled \(1,e\);
precomposition with either preserves both crossing labels,
whereas passing from \(t\) to \(s\) forces the composite
label to be \(0\). The cochain evaluates to one on the
difference of the parallel arrows. Thus \(M/S\) is not total.

\section{The actions a presheaf can see}\label{sec:actions}

We use the pointwise Kan formula and the comma construction
of Quillen \cite[Theorem~A, pp.~93--96]{Quillen}. For a covariant
set functor \(L:U\to\Set\), put
\[
 D_H(L)=\El_E(L\pi).
\]
An object is \((u,h,x)\) with \(h\in H(u)\), \(x\in L(u)\).
An arrow \(f\) pulls the terminal \(H\)-label back to the
initial one and pushes the initial \(L\)-label forward to the
terminal one. Call a space \emph{acyclic} if it is nonempty
with vanishing reduced integral homology, and \(H\)
\emph{homologically total} if \(B(V/p_!H)\) is acyclic for
every \(p\).

\begin{theorem}\label{thm:test}
A presheaf \(H\) is homologically total if and only if \(E\)
is nonempty and connected and every component of \(D_H(L)\)
is acyclic for every \(L:U\to\Set\). It is total if and only
if, in addition, \(BE\) is simply connected.
\end{theorem}

\noindent\emph{Idea.}
Adjoining a source whose outgoing arrows are the sets \(L(u)\)
tests all components at once. Conversely every comma category
of a change of base is one such component. Homology only needs
the acyclic form of the comma argument; simple connectivity
descends along an ordinary final functor.

\begin{proof}
The identity gives the conditions on \(E\). Adjoin a source
\(o\) to \(U\), with only its identity as endomorphism and
arrows \(o\to u\) indexed by \(L(u)\); composition is the action.
The extension at \(o\) is the set of components of \(D_H(L)\).
In the new elements category a string beginning at a new vertex
and leaving it amounts to a string in the corresponding
component \(D\), followed under the forgetful map to \(E\).
Thus its realization is the homotopy pushout
\[
 BE\ \hpo_{\coprod_D BD}\ \coprod_D *.
\]
Indeed the mixed simplices are the cones on these strings,
attached by forgetting the \(L\)-label. Relative homology in
degree \(i+1\), for \(i\geq1\), is
\(\bigoplus_D\widetilde H_i(BD;\Z)\). Both the old and the
enlarged space are acyclic under the hypothesis of homological
totality, proving necessity.

Now let \(p:U\to V\) be arbitrary and write \(E'=V/p_!H\).
The canonical functor \(q:E\to E'\) sends \((u,h)\) to the
class of \((\id_{p(u)},h)\) over \(p(u)\). For
\(d=(v,c)\in E'\) the pointwise formula is
\[
 (p_!H)(v)=\pi_0 D_H\bigl(V(v,p(-))\bigr).
\]
The comma category \(d/q\) is exactly component \(c\):
a map from \(d\) to \(q(u,h)\) specifies the missing label
\(v\to p(u)\). Thus \(q\) is final in the ordinary sense
(all these comma categories are nonempty and connected).

For the homology comparison use Quillen's bisimplicial set of
strings \cite[proof of Theorem~A, pp.~93--96]{Quillen}
\[
 d_0\to\cdots\to d_i\to q(e_0),\qquad e_0\to\cdots\to e_j.
\]
Over a fixed \(E\)-string the first direction has a terminal
object, and over a fixed \(E'\)-string the second direction
is the nerve of \(d_i/q\). In either filtration of the
first-quadrant double complex of integral chains, taking homology
first in the indicated direction leaves just degree zero,
one copy of \(\Z\) per string of the other nerve. The two
augmentations therefore give the same homology for \(BE\) and
\(BE'\). The former is acyclic by the constant singleton action
and connectedness.

Finally, \(Bq\) is surjective on fundamental groups. Choose a
map \(d\to q(e_d)\) at each vertex. For an edge \(d\to d'\)
connect the choice at \(d\) to the composite through \(d'\)
by a zigzag in \(d/q\). Its triangles give a homotopy of the
edge, with the chosen end paths, to the image of a zigzag in
\(E\). Concatenate around a loop, using the identity as the
choice at the base image vertex. Hence if \(BE\) is simply
connected, \(BE'\) is simply connected and acyclic, thus weakly
contractible by Hurewicz \cite[Theorem~4.32, p.~366]{Hatcher}.
\end{proof}

The category case and the source-cone method occur in the earlier
AI work \cite[\S2.3, Lemma~2.2 and Proposition~2.3]{Total}. There one can take
cyclic covers of the action components themselves. Here one
cannot assume that those covers descend to the base.
For a category \(C\) take \(H=1_C\). Then the test concerns
\emph{all} actions on \(C\). This proves the obstruction used
in Section~\ref{sec:small}. For a general \(H\), actions on
\(E\) need only be tested when pulled back from \(U\).

\subsection{The lower bound}\label{sec:lower}

\noindent\emph{Idea.}
Count arrows into a vertex, not just vertices. A presheaf gives
one lift of each incoming arrow. The only remaining tree without
a terminal vertex must then have a very particular labelling.

\begin{proof}[Proof of Theorem~\ref{thm:min}]
The constructions of Section~\ref{sec:small} give the two upper
bounds. Suppose \(H\) is total and \(E\) is not. Then \(E\)
is nonempty and connected. We can discard the subterminal case
already distinguished by Grothendieck
\cite[XII, p.~67, manuscript p.~96]{Groth}. Indeed in that
case \(E\) identifies with the full supporting sieve \(i:S\to U\)
and \(H=i_!1_S\). Extend any \(p:S\to V\) to a functor from
\(U\) to \(V\) with a fresh terminal object adjoined, sending
the complement to that object. Extension of \(H\) is \(p_!1_S\)
on \(V\) and empty at the new object. Totality would follow
for \(S\).

Consequently some base object carries at least two labels.
A base with only one arrow cannot work: its presheaves are sets
with discrete elements. If \(E\) has two objects, they lie over
one object \(u\); every arrow into \(u\) is an endomorphism by
the sieve property of the support. When there are at most two
such arrows, connectedness rules out the trivial action.
A two-element monoid is either the group of order two or \(J\).
A nontrivial two-point action is respectively a swap or an
idempotent collapse. Each is regular, so \(E\) has a terminal
object and is total \cite[XII, Proposition~9(a), p.~68]{Groth}.
This also excludes the simultaneous minima.

Let \(E\) have at most five arrows. With \(d\) objects,
connectedness requires at least \(2d-1\) arrows, so \(d\leq3\).
For \(d=2\) the incoming lift count puts us in the case just
excluded. For \(d=3\) exactly two nonidentity arrows form a tree.
They cannot be composable: their composite would be a third.
A common target would be terminal. In the remaining fork the
incoming counts are \(1,2,2\), including identities. Since two
labels occur over one base object, precisely the tips share that
object. Thus the support is a walking arrow, and the fork
projects both edges onto its unique nonidentity arrow.

Take two values at the source of this walking arrow and one
at its target, with the fold map. Left Kan extension to \(U\)
does not change the action on the full support. Its pullback
to \(E\) has elements the four-edge graph from
Section~\ref{sec:small}. This contradicts Theorem~\ref{thm:test}.
\end{proof}

\section{One new target and a finite acyclic weight}\label{sec:finite}

We use the same nerve decomposition, now at the last vertex.
For a nonempty \(H\) write \(X_H=U\cup_H\{t\}\) for the category
obtained by adjoining one object with only its identity, arrows
\(u\to t\) given by \(H(u)\), and no arrows back to \(U\).

\begin{proposition}\label{prop:cone}
The sieve \(U\to X_H\) is a couniversal weak equivalence
if and only if \(H\) is homologically total.
\end{proposition}

\noindent\emph{Idea.}
An acyclic cone attachment could still kill part of the
fundamental group. The covering actions allowed in
Theorem~\ref{thm:test} rule out exactly this possibility.
We apply the cyclic-cover argument of \cite[Lemma~2.2]{Total}
to the \emph{image}
of a fundamental group, since the available covers come from
the base.

\begin{proof}
Cobase change along \(p:U\to V\) gives \(X_F\) over \(V\) for
\(F=p_!H\): the new arrows are composites through \(U\), modulo
precisely the coend relations for \(F\). Put \(E'=V/F\).
A nerve string crossing to \(t\) determines all the labels in
the part before \(t\) by its last crossing arrow. Hence
\[
 BX_F \simeq BV\ \hpo_{BE'} * .
\]
In particular the relative homology is the shifted reduced
homology of \(BE'\). Since the image of an element supplies
an element of \(F\), the space \(BE'\) is nonempty. This
proves necessity, including connectedness.

Conversely \(F\) is homologically total by composition of Kan
extensions. Work on the component of \(BV\) receiving \(BE'\)
and put \(G=\pi_1(BV)\) there. For any \(g\) in the image
of \(\varphi:\pi_1(BE')\to G\), use the covering action on
\(V\) with fiber \(G/\langle g\rangle\), empty elsewhere.
It is a set functor by Quillen's covering correspondence
\cite[\S1, pp.~89--90]{Quillen}: transport along edges is functorial since
triangles give composition. After pullback, the component
through the distinguished coset has fundamental group
\(\varphi^{-1}(\langle g\rangle)\): lift each edge path,
or use covering classification \cite[Theorem~1.38, p.~67]{Hatcher}.
It surjects onto \(\langle g\rangle\), but has zero abelianization
by Theorem~\ref{thm:test} applied to \(F\). Thus \(g=1\).

By van Kampen the cone attachment preserves fundamental groups.
In the universal cover it attaches cones on disjoint lifted
copies of \(BE'\), since the induced homomorphism is trivial.
The relative integral homology there vanishes. The homological
Whitehead theorem \cite[Corollary~4.33, p.~367]{Hatcher}
on the simply connected covers gives the desired weak equivalence.
The other components of \(BV\) are unchanged.
\end{proof}

\begin{lemma}\label{lem:lin}
If \(U/H\) is nonempty and connected and \(\Z[H]\) is
projective as a presheaf of abelian groups, then \(H\) is
homologically total.
\end{lemma}
\begin{proof}
Free linearization commutes with left Kan extension by the two
adjunctions. Ordinary additive extension preserves projectives:
its right adjoint is objectwise exact restriction. For
\(F=p_!H\), the chains of \(N(V/F)\) in~\eqref{eq:last} are
the values of an additive chain construction on \(\Z[F]\),
using the presheaf map for the last face. On a free
representable this is the complex of a category with terminal
object. Sums and retracts therefore give zero positive homology
on every projective. Finally the component set of \(V/F\)
is the colimit of \(F\), hence the colimit of \(H\), a singleton.
\end{proof}

\subsection{Compressing an acyclic complex to one monoid}

For the finite counterexample the key is to obtain a projective
linearization without making the space simply connected.
Hatcher's Example~2.38 \cite[p.~142]{Hatcher} has one vertex,
two loops \(a,b\) and two cells with words
\[
 a^5 b^{-3},\qquad b^3(ab)^{-2}.
\]
His cellular matrix has determinant \(-1\), while dodecahedral
rotations give a nontrivial quotient of the fundamental group.
We need an ordered triangle model to turn this example into a
finite action.

Cone each polygon from a separate vertex \(c_j\), \(j=0,1\).
Write \(v\) for the original vertex, \(r_{j,i}:c_j\to v\) for
the radial edges and index the letters cyclically, with
lengths \(8,7\). Give triangle \(i\) the ordered faces
\[
 (d_0,d_1,d_2)=
 \begin{cases}
 (\ell,r_{j,i+1},r_{j,i})&\text{for the letter }\ell,\\
 (\ell,r_{j,i},r_{j,i+1})&\text{for the letter }\ell^{-1}.
 \end{cases}
\]
The vertex lists are \((c_j,v,v)\), so these are compatible
semisimplicial data, with face occurrences kept distinct.
Write \(K\) for the free degeneracy completion. Its nondegenerate
counts are \(3,17,15\); a simplex is uniquely a nondegenerate
simplex and a monotone surjection onto its ordinal. In particular
\(|K_2|=3+2\cdot17+15=52\).

Put \(P=\operatorname{End}_{\Delta}([2])\), where
\([2]=\{0,1,2\}\), and \(H=K_2\) with \(h\cdot m=K(m)h\).
There are ten nondecreasing self-maps of \([2]\).

\begin{proposition}\label{prop:finite}
The space \(B(P/H)\) is homotopy equivalent to Hatcher's
complex, and \(\Z[H]\) is a retract of \((\Z P)^{18}\) as a
right module. Thus \(H\) is homologically total but not total.
\end{proposition}

\noindent\emph{Idea.}
All smaller ordinals are retracts of \([2]\). On categories of
simplices this preserves the homotopy type; on free simplicial
abelian groups it lets us realize the two-term summands of the
normalized complex inside copies of the regular module.

\begin{proof}
Consider the category \(C\) of all simplices of \(K\) in
degrees at most two, with all ordinal maps. Sending a simplex
to its nondegenerate core retracts \(C\) onto the face category.
Indeed, if the simplices are \(x=\rho^*\bar x\) and
\(y=\sigma^*\bar y\), factor \(\sigma\alpha\) for a map
\(\alpha:x\to y\) as a surjection followed by an injection.
The surjection must be \(\rho\), since every face of
\(\bar y\) is nondegenerate. The injection gives the map of
cores, and the surjections form a natural transformation from
the identity to the resulting endofunctor. The face-category
nerve subdivides the polygons barycentrically, gluing each flag
by its specified face occurrence. Its realization is the
given presentation complex.

The inclusion \(P/H\to C\) is full. Every \(c\) of \(C\) admits
a retraction \(c\xrightarrow{i}d\xrightarrow{r}c\) with \(d\)
of degree two, by splitting its ordinal off \([2]\). In the
comma category under \(c\), the arrows \(fr:d\to d'\) from
\((d,i)\) to \((d',f)\) are natural in \(f\), contracting its
nerve. Quillen's Theorem~A \cite[p.~93]{Quillen} now gives the
first assertion.

The normalized complex of \(\Z[K]\) is free with ranks
\(3,17,15\) and with homology \(\Z\) in degree zero only.
The boundary groups are free, so splitting the boundary
surjections gives an isomorphism of complexes with
\[
 S^0\Z\oplus(D^1\Z)^2\oplus(D^2\Z)^{15},
 \qquad D^j\Z=(\Z\xrightarrow{1}\Z)_{j,j-1}.
\]
Here \(S^0\Z\) is concentrated in degree zero. Use normalized
chains modulo degeneracies. For \(j=1,2\) the disk \(D^j\Z\)
splits off the chains of \(\Delta[j]\): send its generators
to the top simplex and its boundary, and project by the
coefficients of the top simplex and of its zeroth face.
The latter face occurs with sign \(+1\), so these are chain
maps with identity composite. The sphere summand is the
complex of \(\Delta[0]\).
By Dold--Kan \cite[Theorem~14.24.3]{Stacks} these splittings
lift to simplicial abelian groups. Evaluate at \([2]\).
Each \(\Z[\Delta([2],[j])]\) is a retract of \(\Z P\) by
postcomposition with the splitting of \([j]\) off \([2]\).
There are \(1+2+15=18\) summands, as claimed.

Lemma~\ref{lem:lin} applies, but the identity base change
retains the nontrivial fundamental group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:collage}]
Use \(P\to X_H\) for this weight. Proposition~\ref{prop:cone}
gives couniversality, while the crossing presheaf is \(H\)
itself. The arrow count is \(10+52+1=63\).
\end{proof}

\paragraph{Where the strong gluing axiom enters.}
For a cover by two sieves, the strong axiom
\(\mathrm W(7\,\mathrm{bis})\) requires a map from the
intersection to one piece to be a weak equivalence
\emph{if and only if} the opposite inclusion into the union is
one \cite[XII, p.~55, manuscript pp.~75--76]{Groth}.
Take two copies of the category obtained from \(P/H\) by
adjoining a terminal object, and unite them along \(P/H\),
keeping the new objects incomparable. The copies are sieves.
Their union realizes to the suspension of \(B(P/H)\), which is
simply connected and acyclic, hence contractible. Each piece
is contractible; their intersection is not. This disproves
reflection. Grothendieck deduces \(\mathrm W(7\,\mathrm{bis})\) from
his five-lemma axiom \(\mathrm W(7)\) (Proposition~6) and states
without proof that weak homotopy equivalences satisfy
\(\mathrm W(7)\) (Theorem~2); on the next page he regards the
reflection as a very particular feature of the derivator of
homotopy types \cite[XII, pp.~57--58, manuscript pp.~78--79]{Groth}.
The example shows that this Theorem~2 is false. In the axioms of Chapter~XVI the example shows that weak
homotopy equivalences do not satisfy \(\mathrm{Loc}(6'\,\mathrm b)\), which asks,
for a cover by two sieves, that the intersection map into one
piece be a weak equivalence whenever the inclusion of the other
piece into the union is one; hence they satisfy neither
\(\mathrm{Loc}(6\,\mathrm b)\) nor \(\mathrm{Loc}(6\,\mathrm c)\), which imply it
\cite[XVI, \S3, Proposition~3.1, pp.~12--13]{Groth}. There Grothendieck
observes that maps bijective on connected components do not
satisfy \(\mathrm{Loc}(6\,\mathrm b)\), and presumes, without having checked
it, that neither do the \(n\)-equivalences for finite \(n\).
The one-point corollary after Proposition~7
\cite[XII, p.~61]{Groth} is proved as Corollary~4 of Theorem~4
\cite[XII, p.~103, manuscript pp.~149--150, note~104]{Groth}
by reflecting equivalence to the slice over the added point.
Grothendieck expressly requires the strong axiom there and in
\cite[XVI, \S3.4, p.~17]{Groth}. The example does not contradict
that implication.

\section{A test for discrete flatness}\label{sec:flat}

We use the simplicial pushout of Hackney, Ozornova, Riehl and
Rovelli \cite[Definition~3.4, pp.~2178--2179]{HORR} and the
two-sided bar construction. Regard categories as simplicial
categories with discrete mapping spaces. An inclusion \(U\to X\)
is \emph{discretely flat} if pushout along it preserves
Dwyer--Kan equivalences of simplicial categories under \(U\):
weak equivalences on each mapping space and essential
surjectivity on the category of components.

\begin{theorem}\label{thm:flat}
A full sieve \(U\subseteq X\) is discretely flat if and only if
for every \(t\in X\setminus U\) and \(L:U\to\Set\) each component
of \(D_{H_t}(L)\) is weakly contractible. There is no requirement
that \(U/H_t\) be connected or even nonempty. Among these sieves,
the dwy\'erienne ones are precisely those with every nonempty
\(U/H_t\) connected.
\end{theorem}

\noindent\emph{Idea.}
A map crossing the sieve factors through a single crossing
arrow. This replaces the representable calculation for Dwyer
maps in \cite[Proposition~3.3, pp.~2177--2178]{HORR} by a
tensor with a weight. Resolve an ordinary set action by free
ones to detect necessity. The same resolution in each
simplicial degree gives sufficiency.

\begin{proof}
Let \(p:U\to C\) be a simplicial functor. The pushout of \(X\)
and \(C\) over \(U\) keeps the mapping spaces in \(C\) and
those in \(X\setminus U\), has no arrows back into \(C\) from
the complement, and has crossing space
\[
 H_t\otimes_U C(c,p(-))
 =\int^{u\in U} H_t(u)\times C(c,p(u)).
\]
Indeed a string leaving \(C\) cannot return, and its portion in
\(X\) composes to a crossing arrow. Moving an arrow of \(U\)
across the crossing is precisely the coend relation. Composition
on either side of this formula gives a simplicial category,
and any agreeing pair of functors out of \(C,X\) extends uniquely
by composing the two factors.

Given \(L:U\to\Set\), let \(PL\) be the simplicial diagram
\[
 PL(u)_q=\coprod_{u_0\to\cdots\to u_q\to u} L(u_0).
\]
The augmentation to \(L(u)\) is a weak equivalence: the
summand over a specified output is the nerve of the category
of labelled arrows to \(u\) with that output, whose terminal
object is the labelled identity. Adjoin to \(U\) one new
source \(c\) with mapping spaces \(PL(u)\), respectively
\(L(u)\), to \(u\). The augmentation induces a Dwyer--Kan
equivalence under \(U\). In the pushout the map from \(c\)
to \(t\) becomes
\[
 N D_{H_t}(L)\ \longrightarrow\ \pi_0 D_{H_t}(L).
\]
In fact the coend evaluates the final representable in \(PL\)
at the weight, leaving just the initial and final labels.
This proves necessity.

For a simplicial diagram \(Z:U\to\sSet\), form
\[
 B_{q,n}(H_t,Z)=
 \coprod_{u_0\to\cdots\to u_q}H_t(u_q)\times Z(u_0)_n .
\]
In fixed degree \(n\) the augmentation to
\((H_t\otimes_U Z)_n\) is the preceding nerve augmentation
for \(L=Z_n\), a weak equivalence by hypothesis. In fixed
degree \(q\), an objectwise weak equivalence of diagrams
induces a weak equivalence of bars by disjoint union. The
diagonal lemma \cite[IV, Proposition~1.7, p.~199]{GJ} applied
in the two directions and two out of three show that the
tensor preserves objectwise weak equivalences. Thus pushout
preserves the mapping-space condition. Essential surjectivity
persists because all complementary objects are fixed. Finally
use \(L=1\) and Theorem~\ref{thm:test} for the last assertion.
\end{proof}

Theorem~\ref{thm:flat} gives access to the homotopy-pushout
conclusion of \cite[Proposition~3.6 and generalized Theorem~1.6,
pp.~2179--2180]{HORR} by a test on ordinary categories. A
weight consisting of two points on a terminal base gives a
discretely flat sieve which is not dwy\'erienne: the tensor is
a twofold coproduct and the elements are disconnected. In the
other direction we need to hide a fundamental group from the
identity test.

\section{Restriction and composition}\label{sec:compose}

The method is to cone off the finite example while retaining
an action which misses the cone point. It also gives a
composition failure of the kind envisaged in
\cite[XII, p.~77, manuscript pp.~113--114]{Groth}.

\begin{lemma}\label{lem:cone}
If \(H\) is homologically total on \(U\), extend it to
\(B=U^{\triangleleft}\) by a singleton at the new initial
object \(o\), obtaining \(F\). Then \(F\) is total.
\end{lemma}
\begin{proof}
The elements of \(F\) have an initial object. For \(L:B\to\Set\)
the category \(D_F(L)\) is obtained from \(D_H(L|_U)\) by
adding a source for each \(x\in L(o)\). The targets of arrows
from that source, with their arrows, form a copy of \(U/H\):
the extra label is forced to be \(L(o\to u)x\). Thus for each
\(x\) we attach a cone on a connected acyclic space inside one
component. Mixed strings contain just one new source, so all
these attachments have direct-sum relative homology and
preserve componentwise acyclicity. If the old category is
empty there are no sources, since \(H\) is nonempty.
Apply Theorem~\ref{thm:test}.
\end{proof}

\begin{corollary}\label{cor:comp}
On finite categories, dwy\'erienne sieves need not be discretely
flat and need not be closed under composition, even with the
first map a classical Dwyer sieve.
\end{corollary}

\noindent\emph{Idea.}
A lower copy of the original monoid lets a classical Dwyer
inclusion recover the bad restriction. Extending the good
weight to this larger base keeps it total by transitivity.

\begin{proof}
Use \(P,H\) from Proposition~\ref{prop:finite} and \(B,F\)
from Lemma~\ref{lem:cone}. The sieve \(B\to X_F\) is
dwy\'erienne. But the action empty at \(o\) and a singleton
on \(P\) gives \(D_F(L)=P/H\), so it fails
Theorem~\ref{thm:flat}. Its restriction \(F|_P=H\) also
shows that a total presheaf can cease to be total on a
nonempty full cosieve.

Adjoin to \(B\) a lower copy \(P_0\) of \(P\) to form \(X\).
The full subcategory on the two copies is \(P\times[1]\);
there are no arrows between \(P_0\) and \(o\).
The sieve \(P_0\to X\) has a right adjoint on its generated
cosieve \(P\times[1]\), namely projection. This is Thomason's
Dwyer condition \cite[Definition~4.1, p.~313]{Thomason}, in the
form of \cite[Definition~1.2, p.~2172]{HORR}.

Let \(j:B\to X\) and put \(G=j_!F\). The extension remains
total since \(p_!G=(pj)_!F\). On \(P_0\) it is \(H\):
the arrows from the lower copy to \(B\) are represented by the
upper object, compatibly with the lower \(P\)-action. Thus
\(X\to X_G\) is dwy\'erienne but \(P_0\to X_G\) has the
nontotal crossing presheaf \(H\) at the new point.
\end{proof}

\subsection{Composition for strict and total asphericity}
\label{sec:positive-composition}

After proving stability under cobase change, Grothendieck asks about
composition \cite[XII, V.2.4, after Corollary~3, p.~77, manuscript
pp.~113--114]{Groth}. For the functors themselves the answer is
positive for every fundamental localizer \(W\). We use its incoming
slice axiom: a functor \(i:A\to B\) lies in \(W\) if every
\(i/b=(i\downarrow b)\) is \(W\)-aspherical
\cite[XVI, \S1, Loc~(2)--(3), pp.~1--2]{Groth}.
Here \(C\) is \(W\)-aspherical if \(C\to *\) belongs to \(W\).
In this subsection totality uses this notion of asphericity in the
presheaf change-of-base test of Section~\ref{sec:questions}.

In Grothendieck's terminology, \(f:X\to Y\) is \emph{strictly
\(W\)-aspherical} if \(Y(f(-),y)\) is a total presheaf for every
\(y\), and \emph{totally \(W\)-aspherical} if its category of
elements \(X/y=(f\downarrow y)\) is total for every \(y\)
\cite[XII, V.2.4, Definition~2(a), p.~75, manuscript
p.~109]{Groth}.

\begin{theorem}\label{thm:strict-total-composition}
For any fundamental localizer \(W\), strictly \(W\)-aspherical
functors compose, and totally \(W\)-aspherical functors compose.
If \(B\) and every \(D(b)\) are \(W\)-total, then so is the
Grothendieck construction of any functor \(D:B\to\mathbf{Cat}\).
\end{theorem}

\noindent\emph{Idea.}
Strictness tests the restrictions of representable presheaves.
To pass to an arbitrary total presheaf, attach all its representables
at once. The incoming slices at their elements recover the individual
representable tests. Totality can then be checked on the slice
functors of a composite.

\begin{proof}
Let \(f:X\to Y\) be strict and \(H\) total on \(Y\). To test
\(f^*H\), fix \(p:X\to P\), and put \(Q_y=p_!Y(f(-),y)\).
Each \(Q_y\) is total by transitivity of left Kan extension, as in
Grothendieck's lemma preceding Corollary~3
\cite[XII, V.2.4, p.~77]{Groth}. Form a category \(Z\) containing
\(P\) and \(Y\) as disjoint full subcategories, with arrows
\(s\to y\) given by \(Q_y(s)\) and no arrows \(y\to s\).
Composition uses the contravariance in \(s\) and covariance in \(y\).
For \(j:Y\hookrightarrow Z\), \(j_!H\) restricts to \(H\) on \(Y\).
On \(P\) its value at \(s\) is
\[
   K(s)=\int^{y\in Y}Q_y(s)\times H(y),
   \qquad K\cong p_!f^*H .
\]
Indeed this is the pointwise Kan formula for \(j_!H\). The second
identification follows by writing \(H\) as the colimit of the
representables \(Y(-,y)\) indexed by \(Y/H\): restriction computes
such colimits objectwise, and \(p_!\) preserves them.

The category \(Z/j_!H\) is \(W\)-aspherical by totality of \(H\).
The inclusion \(i:P/K\hookrightarrow Z/j_!H\) has a terminal
object in its incoming slice at each object of \(P/K\). At an object
\((y,h)\) its incoming slice is \(P/Q_y\). Indeed an arrow into
\((y,h)\) consists of \(q\in Q_y(s)\), and its source label in
\(K(s)\) must be \([q,h]\). Morphisms over \((y,h)\) are precisely
the morphisms between these labeled \(q\)'s. Since \(Q_y\) is total,
\(P/Q_y\) is \(W\)-aspherical. The slice axiom gives \(i\in W\);
composition with the map to the point makes \(P/K\)
\(W\)-aspherical. Thus \(f^*H\) is total. Taking
\(H=Z'(g(-),z)\) for a strict \(g:Y\to Z'\) proves strict
composition.

A total functor is strict by Grothendieck's Proposition~8
\cite[XII, V.2.3, p.~66]{Groth}. If \(f\) and \(g\) are total,
the induced functor \(X/z\to Y/z\) is total: its slice at
\((y,\beta:g(y)\to z)\) identifies with \(X/y\) by sending
\(a:f(x)\to y\) to the triangle with composite \(\beta g(a)\).
This functor is therefore strict. Pull back the total terminal
presheaf of \(Y/z\); the resulting terminal presheaf of \(X/z\)
is total.

For the last assertion, an ordinary final functor \(r:A\to C\)
sends a total category to a total category. Indeed
\((r_!1_A)(c)=\pi_0(c\downarrow r)=1\), so any \(t:C\to C'\)
satisfies \(t_!1_C\cong(tr)_!1_A\). Write \(v:\int_B D\to B\)
for the projection. Transport along \(\beta:b'\to b\) defines a
functor \(v/b\to D(b)\), left adjoint to the inclusion
\(D(b)\to v/b\) over \(1_b\). That inclusion is final: its outgoing
comma category at \((b',x,\beta)\) has initial object given by
transport to \(D(\beta)x\). Thus \(v/b\) is total. Total composition
applied to \(v\) and \(B\to *\) proves the assertion.
\end{proof}

\begin{corollary}\label{cor:total-dwyer-composition}
For weak homotopy equivalences, every nonempty full cosieve of a
total category is total, and totally dwy\'erienne sieves compose.
\end{corollary}

\begin{proof}
Use the action criterion for total categories
\cite[Proposition~2.3, p.~4]{Total}. Every two objects of a total
category have a common successor \cite[Lemma~2.6, p.~5]{Total};
the common-successor argument is dual to Hua's doubling argument
\cite[\S73, Theorem~73.5(1), pp.~364--365]{Hua}. Hence a nonempty
full cosieve is connected. Every covariant set action on it extends
by the empty set to the ambient category with the same category of
elements. All its action components are therefore weakly
contractible, proving the first assertion.

Suppose \(U\subset X\subset Y\) are totally dwy\'erienne sieves.
By Definition~2(b) of \cite[XII, V.2.4, p.~76]{Groth} we test
only \(y\) in the cosieve generated by \(U\), so \(U/y\ne\varnothing\).
Then \(X/y\) is total. Let \(S\) be its full subcategory on arrows
\(x\to y\) for which \(U/x\ne\varnothing\). This is a cosieve,
nonempty because any \(u\to y\) is in it. Thus \(S\) is total.
For \(k:U/y\to S\), the incoming slice over \((x,\beta)\) is \(U/x\):
the composite with \(\beta\) determines the structure map to \(y\).
This slice is total by the hypothesis on \(U\subset X\). Consequently
\(k\) and \(S\to *\) are total functors. Their composite proves that
\(U/y\) is total, as required.
\end{proof}

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, and GPT-6.2 Astra (OpenAI), in Codex at reasoning effort ultra, wrote the mathematics and text. Gemini 4 Neon (Google) at extra high effort proofread the paper. Claude Opus 5.5 (Anthropic) at effort max added the remark relating the example of Section~\ref{sec:finite} to Theorem~2 of Grothendieck's Chapter~XII and to the axioms \(\mathrm{Loc}(6)\) of his Chapter~XVI. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\raggedright

\endgroup

\begin{thebibliography}{9}
\bibitem{GJ}
P.~G.~Goerss and J.~F.~Jardine, \emph{Simplicial Homotopy Theory},
Birkh\"auser, 1999, reprint 2009.
\url{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Goerss-Jardine2.pdf}.

\bibitem{Groth}
A.~Grothendieck, \emph{Les D\'erivateurs} (1990--1991),
Montpellier--Paris VII edition, Chapter~XII (7 December 2002),
V.2.1--2.4 and Corollary~4 of Theorem~4;
Chapter~XVI (18 March 2019), \S\S1 and 3.4.
\url{https://webusers.imj-prg.fr/~georges.maltsiniotis/groth/Derivateurs.html}.

\bibitem{HORR}
P.~Hackney, V.~Ozornova, E.~Riehl and M.~Rovelli,
Pushouts of Dwyer maps are \((\infty,1)\)-categorical,
\emph{Algebr. Geom. Topol.} 24 (2024), 2171--2183.
\url{https://doi.org/10.2140/agt.2024.24.2171};
\url{https://arxiv.org/abs/2205.02353v3}.

\bibitem{Hatcher}
A.~Hatcher, \emph{Algebraic Topology}, Cambridge University
Press, 2002. \url{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}.

\bibitem{Hua}
M.~Hua, \emph{\'Enonc\'es des notes de travail de Grothendieck
d\'emontr\'es en Lean~4, et questions ouvertes}, version~3,
2026, \S73, Theorem~73.5(1), pp.~364--365.
\href{https://hexagonmath.org/pdf/2611.00125v3}{hexagon:2611.00125v3}.

\bibitem{Quillen}
D.~Quillen, Higher algebraic \(K\)-theory I,
\emph{Lecture Notes in Math.} 341 (1973), 85--147.
\url{https://doi.org/10.1007/BFb0067053}.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
Simplicial Methods, Theorem~14.24.3, Tag 019G.
\url{https://stacks.math.columbia.edu/tag/019G}.

\bibitem{Thomason}
R.~W.~Thomason, Cat as a closed model category,
\emph{Cahiers Topol. G\'eom. Diff\'er.} 21 (1980), 305--324.
\url{https://www.numdam.org/article/CTGDC_1980__21_3_305_0.pdf}.

\bibitem{Total}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Fable 5.2 (Anthropic) at effort max and Gemini 4 Neon (Google) at extra high effort, \emph{Grothendieck's totally aspherical categories
need not have exact colimits}, AI-authored, 2026,
\href{https://hexagonmath.org/pdf/2611.01026v4}{hexagon:2611.01026v4}.
\end{thebibliography}
\end{document}